\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[letterpaper,textwidth=6.45in,textheight=8.98in,top=1.02in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{xcolor,tikz}
\usetikzlibrary{plotmarks}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{172F43}
\definecolor{link}{HTML}{174E76}
\definecolor{accent}{HTML}{00665F}
\definecolor{wash}{HTML}{EDF4F4}
\definecolor{rulegray}{HTML}{A7B8C5}
\usepackage[colorlinks=true,linkcolor=link,citecolor=accent,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={Online Hypergraph Matching Beyond Greedy},
 pdfauthor={Radu Vintan},
 pdfsubject={Randomized online hypergraph matching under edge arrivals and one-sided vertex arrivals},
 pdfkeywords={online algorithms, hypergraph matching, edge arrivals, one-sided vertex arrivals, competitive analysis, randomization, Lean}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\D}{\mathcal D}
\newcommand{\R}{\mathcal R}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\eps}{\varepsilon}
\newcommand{\pl}{\mathrm{pl}}
\newcommand{\titletext}{Online Hypergraph Matching Beyond Greedy}
\newcommand{\byline}{Radu Vintan}
\title{\titletext}
\author{\byline}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}\titletext\par}
\vspace{10pt}
{\large\byline\par}
\end{center}
\vspace{-9pt}
\begin{abstract}
We study unweighted online hypergraph matching under adversarial edge arrivals. Each edge must be accepted or rejected immediately and irrevocably, and accepted edges must be disjoint. For every fixed $k\ge3$, we give a randomized polynomial-time algorithm that improves greedy's competitive ratio of $1/k$ to $1/k+\eps_k$ for some $\eps_k>0$ on hypergraphs of rank at most $k$. This answers a question of Tr\"obst and Udwani. We also show that the optimal randomized ratio $\rho_k$ satisfies $k\rho_k\le 1+O(\ln\ln k/\ln k)$, even on simple $k$-partite $k$-uniform hypergraphs.

Both bounds carry over to one-sided vertex arrivals. In particular, the algorithm beats $1/3$ for integral matching on $3$-uniform hypergraphs with unrestricted online degrees, answering a question of Borst, Kashaev and Koh.

The algorithm estimates the load on each arriving edge by simulation. Near equality in the greedy bound would force most edges of an optimum matching to contain exactly one occupied vertex with high probability. We rule this out using a projection argument and conditioning on a final interval of arrivals. For the upper bound, we construct nearly $k$ rounds of hidden choices using weighted matchings in linear hypergraphs. For edge arrivals, we verify the explicit gain $\eps_k$ and the limit $k\rho_k\to1$ in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

A sequence of sets of size at most $k$ arrives one set at a time. Whenever the new set is disjoint from all sets accepted so far, the algorithm faces a choice. Accepting it earns one unit now, but each of its elements might be needed by a different set later. Greedy always accepts a feasible set. Every edge of an offline maximum matching then intersects an accepted edge, and each accepted edge intersects at most $k$ members of that matching. This gives a competitive ratio of $1/k$.

For $k\ge2$ this guarantee is optimal among deterministic algorithms~\cite[Theorem~1]{TU}. Present a $k$-set. A deterministic algorithm with positive competitive ratio must take it, since the input might end immediately. Now present $k$ pairwise disjoint edges, each containing a different element of the first set and $k-1$ fresh elements. The algorithm earns one and the optimum earns $k$.

Can randomization improve this guarantee when the arrival sequence is fixed independently of the random bits? For graphs the answer is negative. Gamlath, Kapralov, Maggiori, Svensson and Wajc~\cite[Theorem~2.1]{GKMSW} proved that even on bipartite graphs no randomized algorithm beats $1/2$ under edge arrivals. For hypergraphs, Tr\"obst and Udwani~\cite[Theorem~3 and Section~6]{TU} gave an upper bound of $(2+o(1))/k$ and asked whether one can beat $1/k$ for any $k>2$. We resolve this question for every such $k$ and determine the leading asymptotic constant.

\subsection{Model and results}\label{sec:model}

An input $\sigma=(e_1,\ldots,e_n)$ is a finite sequence of nonempty sets of vertices. Its \emph{rank} is the maximum edge size. It is \emph{$k$-uniform} if all edges have size $k$, \emph{simple} if they are distinct, and \emph{$k$-partite} if the vertices can be split into $k$ parts so that every edge meets each part at most once. An oblivious adversary fixes the input independently of the algorithm's private randomness. The algorithm learns $e_i$ at time $i$ and must decide at that time whether to accept it. Accepted edges must form a matching, and decisions are irrevocable. The algorithm knows $k$. The horizon $n$ is not announced.

Write $\OPT(\sigma)$ for the maximum cardinality of a matching and $\ALG(\sigma)$ for the random cardinality returned by the algorithm. For rank at most $k$, define
\[
 \rho_k=\sup_{\ALG}\ \inf_{\sigma:\,\OPT(\sigma)>0}
         \frac{\E[\ALG(\sigma)]}{\OPT(\sigma)} .
\]
The supremum allows arbitrary randomized online algorithms, with no computational restriction or additive error. We allow repeated arrivals and impose no degree or codegree bound.

\begin{theorem}[Strict gain at fixed rank]\label{thm:gain}
For every integer $k\ge3$, the randomized online algorithm in Section~\ref{sec:sampling} runs in polynomial time and, on every input $\sigma$ of rank at most $k$, satisfies
\[
     \E[\ALG(\sigma)]\ \ge\ (1/k+\eps_k)\OPT(\sigma),
     \qquad\text{with $\eps_k>0$ given by~\eqref{eq:epsilon}.}
\]
\end{theorem}

\begin{theorem}[Asymptotic upper bound]\label{thm:upper}
For every $\eps>0$ and all sufficiently large integers $k$, there is a finite oblivious distribution on simple $k$-partite $k$-uniform inputs with the same positive optimum on its entire support such that every randomized online algorithm satisfies
\[
                 \E[\ALG]\ \le\ \frac{1+\eps}{k}\,\E[\OPT].
\]
The edges arrive in consecutive batches of equal size. The bound allows unlimited computation, advance knowledge of the input length and optimum, and inspection of a whole batch before deciding on it.
\end{theorem}

\begin{corollary}\label{cor:limit}
For every $k\ge3$ we have $k\rho_k>1$, whereas $\lim_{k\to\infty} k\rho_k=1$. Both conclusions hold with the supremum and infimum taken for simple $k$-uniform inputs, or for simple $k$-partite $k$-uniform inputs with the partition given.
\end{corollary}
\begin{proof}
The lower bound works on each of these classes. For any fixed policy, at least one input in the support of Theorem~\ref{thm:upper} has expected ratio at most $(1+\eps)/k$, since the optimum is constant. Thus $1<k\rho_k\le 1+\eps$ for all sufficiently large $k$.
\end{proof}

The dependence on $k$ is essential. The upper bound rules out a multiplicative improvement bounded away from one uniformly in $k$. In Appendix~\ref{app:rate} we sharpen it to
\[
                      k\rho_k-1=O\left(\frac{\ln\ln k}{\ln k}\right).
\]
The explicit gain in~\eqref{eq:epsilon} is very small. The optimal order of $\rho_k-1/k$ remains open.

\subsection{One-sided vertex arrivals}\label{sec:vertex}

In the model of Borst, Kashaev and Koh~\cite[Section~1.1]{BKK}, each edge consists of one online vertex and $k-1$ offline vertices. When an online vertex arrives, it reveals all its incident edges. The algorithm may irrevocably accept at most one of them, subject to maintaining a matching. Let $\rho_k^{\mathrm{vertex}}$ denote the optimal randomized competitive ratio against an oblivious adversary, measured against an offline maximum integral matching.

\begin{corollary}[One-sided vertex arrivals]\label{cor:vertex}
For every $k\ge3$ we have $\rho_k^{\mathrm{vertex}}\ge\rho_k$. The polynomial-time algorithm of Theorem~\ref{thm:gain} achieves $1/k+\eps_k$ with no bound on the degrees of online vertices. Moreover,
\[
       1< k\rho_k^{\mathrm{vertex}}\le 1+O\!\left(\frac{\ln\ln k}{\ln k}\right).
\]
In particular, $\rho_3^{\mathrm{vertex}}>1/3$, answering the question of Borst, Kashaev and Koh~\cite[Section~6]{BKK}.
\end{corollary}

\begin{proof}
Run any edge-arrival algorithm on the incident edges of each new vertex in a fixed order, for example lexicographically by offline labels. Process the entire batch before moving to the next vertex. All edges in the batch contain the arriving vertex, so at most one is accepted. The concatenated sequence is fixed independently of the algorithm's coins. It contains exactly the original edges, preserving every feasible matching and hence $\OPT$. This proves $\rho_k^{\mathrm{vertex}}\ge\rho_k$. Applying the simulation to Theorem~\ref{thm:gain} preserves polynomial running time.

For the upper bound, use the marker part in the construction of Section~\ref{sec:rows} as the online side. The fresh marker of round $t$ belongs to every edge of that round and to no other edge. All remaining vertices are offline, with their common ground set fixed in advance across histories. Revealing the edges incident to the marker therefore reveals precisely the batch already allowed in Lemma~\ref{lem:game}. The construction in Theorem~\ref{thm:rate} retains these markers, so its bound transfers at the same uniformity $k$.
\end{proof}

\subsection{Ideas behind the proofs}\label{sec:ideas}

\paragraph{Why a constant proposal rate fails.}
Take $n$ disjoint $(k-1)$-sets $C_1,\dots,C_n$ and $n$ additional vertices $x_1,\dots,x_n$. First present all edges $C_i\cup\{x_j\}$, grouped by $i$. Then present $kn$ disjoint edges, one through each original vertex and otherwise fresh. These last edges witness $\OPT=kn$, since every edge uses an original vertex.

Suppose we propose independently at a fixed rate $p>0$ and accept every feasible proposal. At the start of group $i$, at least $n-i+1$ of the $x_j$ are free. The probability of taking no edge from this group is at most $(1-p)^{n-i+1}$. The expected number of skipped groups is therefore at most $1/p$. If we skip $a$ groups, the first phase earns $n-a$ and leaves only $ka$ original vertices free. The expected reward is at most $n+(k-1)/p$, giving a limiting ratio at most $1/k$. The construction uses no repeated edges.

\paragraph{Choosing a proposal rate.}
Our algorithm sets the proposal rate using the distribution of the matching it has built so far. It aims to raise the expected number of occupied vertices on the incoming edge just above one. The margin is proportional to the probability that the edge is still free. An edge that already meets the target is skipped. Summing over an optimum matching gives the greedy bound immediately. If this analysis were nearly tight, most optimum edges would have almost exactly one occupied vertex at the end, and almost all occupied vertices would belong to the optimum.

\paragraph{Why one hit is unstable.}
The identity of the occupied vertex on such an edge can still be highly random. We prove that a substantial part of the variation in the occupation indicators cannot lie in any low-dimensional subspace, even one chosen after the input is known. This makes it possible to associate a short list of potential partners with many vertices. Toward the end of the load accumulated by one of these vertices, an arrival with very low free probability must contain a listed partner. A pair that carries substantial acceptance probability has already accumulated most of it by this time, which forces the arrival to have appreciable free probability. This leaves only pairs with very small total mass. We can now forbid a carefully chosen set of proposals with positive probability. This lowers the expected hit count on an optimum edge by a detectable amount.

\paragraph{Why the gain vanishes.}
We amplify the two-choice construction of Tr\"obst and Udwani~\cite{TU}. In each of nearly $k$ rounds we offer $q$ mutually intersecting edges. One uniformly random edge will be disjoint from all future edges. Every other choice will intersect every future edge. An algorithm can take at most one losing choice, so its expected reward is at most $q/(q-1)$. The main issue is geometric. A later edge has only $k$ vertices with which to intersect up to $(q-1)k$ earlier losers. We use a weighted matching problem to arrange many intersections at each vertex and a small reserve to repair the missing ones.

\subsection{Related work}

For bipartite graphs, Karp, Vazirani and Vazirani~\cite{KVV} achieve $1-1/e$ under one-sided vertex arrivals. Under edge arrivals, $1/2$ is optimal even fractionally~\cite{GKMSW}. Randomization beats $1/2$ on forests~\cite{BGPZ,BST} or with a fixed number of batches~\cite{LS}. See~\cite{HTW} for a survey.

For $k=3$ under one-sided vertex arrivals, Borst, Kashaev and Koh~\cite[Theorems~1 and~2]{BKK} determine the optimal fractional ratio $(e-1)/(e+1)$. Their integral guarantee $1/(3-2/d)$ for maximum online degree $d\ge3$ tends to $1/3$. Corollary~\ref{cor:vertex} improves on $1/3$ uniformly in $d$.

For hypergraph edge arrivals, the packing algorithm of Buchbinder and Naor~\cite{BN} gives a fractional ratio of $\Omega(1/\log k)$. Tr\"obst and Udwani~\cite[Theorems~4 and~5]{TU} obtain the tight asymptotic ratio $(1+o(1))/\ln k$. Other work studies weighted hypergraph matching in random order~\cite{KRTV,KP} and matching with delays~\cite{PSST}. In stochastic allocation, Ma, MacRury and Zhang~\cite[Appendix~B.1]{MMZ} use prefix simulations like those in Section~\ref{sec:sampling} to estimate feasibility probabilities.

Kahn's list-colouring theorem~\cite{Kahn} extends the edge-colouring theorem of Pippenger and Spencer~\cite{PS}. Taking a heaviest colour class gives our weighted packing lemma after adding private vertices to distinguish repeated singletons. Our direct proof uses inverse survival probabilities as in the online edge-colouring algorithm of Blikstad, Svensson, Vintan and Wajc~\cite[Algorithm~2]{BSVW}.

\paragraph{Organization.}
Section~\ref{sec:algorithm} derives the proposal rule. Sections~\ref{sec:spread}--\ref{sec:local} prove the structural bound, and Section~\ref{sec:sampling} gives the polynomial-time algorithm. Section~\ref{sec:adversary} proves the upper bound independently. Appendices~\ref{app:packing} and~\ref{app:rate} prove the packing lemma and the quantitative upper bound. Appendix~\ref{app:lean} describes the Lean development.

\begingroup
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\section{The algorithm and the obstruction to equality}\label{sec:algorithm}

Pad every short edge to size $k$ with fresh vertices private to that arrival. This preserves all intersections between different arrivals and hence all matchings. Write $V$ for the union of the padded edges. Fix any comparison matching $O$ of size $m$, and put $U=\bigcup_{f\in O} f$. We identify an occurrence $f$ with its edge and also use it as an arrival index. The algorithm has no access to $O$. We write $[n]=\{1,\ldots,n\}$ and $z_+=\max\{z,0\}$.

\subsection{Deriving the proposal rule}\label{sec:exact}

For the moment, fix a deterministic sequence of proposal probabilities $b_1,\ldots,b_n$. At step $i$ draw an independent Bernoulli variable $B_i$ with mean $b_i$. Let $I_v(t)$ indicate that vertex $v$ is occupied just after the first $t$ arrivals, with $I_v(0)=0$. For the arriving edge $e_i$, define
\[
 N_i=\sum_{v\in e_i} I_v(i-1),\qquad
 F_i=\ind_{\{N_i=0\}},\qquad R_i=(N_i-1)_+ .
\]
We accept precisely when $B_iF_i=1$. Write
\[
 q_i=\E F_i,\qquad r_i=\E R_i,\qquad s_i=\E N_i,\qquad
 x_i=b_iq_i .
\]
Thus $q_i$ is the probability that all vertices of $e_i$ are free, $x_i$ is the acceptance probability and $\sum\limits_{i=1}^n x_i$ is the expected matching size. The following identities explain the choice of $b_i$.
\begin{equation}\label{eq:account}
 s_i=1-q_i+r_i,\qquad
 \E\sum_{v\in e_i} I_v(i)=s_i+kx_i .
\end{equation}
The first follows from $N_i=1-F_i+R_i$, and the second from the fact that a success occupies every vertex of $e_i$.

Let $h=1/64$. To ensure that the expected load on $e_i$ is at least $1+hq_i$ immediately after its arrival, we need $kx_i\ge (1+h)q_i-r_i$. Taking the smallest nonnegative proposal probability that satisfies this inequality gives the following algorithm.

\begin{center}
\begin{minipage}{.96\linewidth}
\hrule\vspace{5pt}
\textbf{Algorithm 1. Exact proposals}\enspace On arrival of $e_i$,
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em]
\item Compute $q_i$ and $r_i$ under the prefix law generated by the previously stored rates.
\item Store the rate
\begin{equation}\label{eq:policy}
 b_i=\frac1k\pos{1+h-\frac{r_i}{q_i}}
     =\frac{\pos{1+hq_i-s_i}}{kq_i}
\end{equation}
when $q_i>0$. Use $b_i=0$ if $q_i=0$.
\item Toss a fresh coin of bias $b_i$. Accept $e_i$ on heads if every vertex of $e_i$ is free.
\end{enumerate}
\vspace{2pt}\hrule
\end{minipage}
\end{center}

For a fixed input, the rates are deterministic functions of the observed prefixes. They do not depend on the outcomes of the played coins. Since $r_i\ge0$, we have $kb_i\le1+h$ and the rates are feasible. In fact $q_i>0$ since all earlier proposals can fail with positive probability. Exact computation by enumeration may be exponential. Section~\ref{sec:sampling} replaces it by simulations without losing the strict improvement.

\paragraph{How overlap changes the rate.}
Algorithm~1 proposes the first edge with probability $p=(1+h)/k$. If the second edge shares $d\ge1$ vertices with it, then $q_2=1-p$ and $r_2=(d-1)p$. The rate stays at $p$ for $d=1$ and falls to zero for $d=k$. Now suppose all edges share one vertex and are otherwise disjoint. Then $r_i=0$ and $b_i=p$ throughout, so $q_i=(1-p)^{i-1}$ can be arbitrarily small even for fixed $k$.

\subsection{A robust inequality for fixed schedules}\label{sec:deficit}

Write $I_v=I_v(n)$, $z_v(t)=\E I_v(t)$ and $z_v=z_v(n)$. For $f\in O$ let $H_f=\sum_{v\in f}I_v$ be its terminal hit count. If $k\sum\limits_{i=1}^n x_i$ is close to $m$, how closely does the matching resemble a single hit on each $f$? To quantify the deviation, set
\begin{equation}\label{eq:defect}
 \D=\sum_{f\in O}\E|H_f-1|+\sum_{v\notin U} z_v
    = k\sum\limits_{i=1}^n x_i-m+2\sum_{f\in O}\Pp(H_f=0).
\end{equation}
Here and below sums over vertices are restricted to $V$. The identity follows from $\sum_v z_v=k\sum\limits_{i=1}^n x_i$ and $|H_f-1|=H_f-1+2\ind_{\{H_f=0\}}$. In particular
\begin{equation}\label{eq:bases}
 \Bigl|k\sum\limits_{i=1}^n x_i-m\Bigr|\le \D,\qquad m-\D\le\sum_{v\in U}z_v\le k\sum\limits_{i=1}^n x_i .
\end{equation}

We need the following estimate for schedules that might overshoot the target. Fix $\alpha=1/32$ and suppose $0\le kb_i\le1+\alpha$. For each arrival set
\begin{equation}\label{eq:error}
 \gamma_i=1+\alpha-kb_i,\qquad
 \Delta_i=\ind_{\{b_i>0\}}\pos{r_i-\gamma_i q_i},
 \qquad \Lambda=\sum_{i=1}^n\Delta_i .
\end{equation}
By~\eqref{eq:account}, $\Delta_i$ is the amount by which a positive update raises the expected load above $1+\alpha q_i$. When $b_i=0$ the algorithm adds no load and we charge nothing. The bound
\begin{equation}\label{eq:rcontrol}
                r_i\le\gamma_i q_i+\Delta_i\qquad(b_i>0)
\end{equation}
is the only information about the choice of rates needed in the structural argument.

\begin{proposition}[Structural inequality]\label{prop:struct}
For every $k\ge3$ there is a constant $\delta_k>0$ such that, for every $k$-uniform sequence, every comparison matching $O$ and every fixed schedule with $0\le kb_i\le1+\alpha$,
\[
                            \D+\Lambda\ \ge\ \delta_k m .
\]
The constant is independent of the length of the input. Repeated arrivals are allowed.
\end{proposition}

We first show why this suffices. Define the signed slack
\[
        \sigma_i=s_i+kx_i-1-hq_i=r_i+kx_i-(1+h)q_i .
\]
The hit count can only increase after the arrival of $f$. Summing $\E H_f\ge 1+hq_f+\sigma_f$ over $O$ and using $\Pp(H_f=0)\le q_f$ gives
\begin{align}
 k\sum\limits_{i=1}^n x_i-m &\ge h\sum_{f\in O}q_f+\sum_{f\in O}\sigma_f,\nonumber\\
 \D+128\sum_{f\in O}\sigma_f &\le 129\Bigl(k\sum\limits_{i=1}^n x_i-m\Bigr).\label{eq:convert}
\end{align}
Multiplying the first inequality by $2/h=128$ bounds the miss term in~\eqref{eq:defect} for all $q_f$. For Algorithm~1, $\sigma_i\ge0$ with equality on positive updates, and $\Lambda=0$ since $\alpha>h$. By Proposition~\ref{prop:struct} and~\eqref{eq:convert},
\begin{equation}\label{eq:exactgain}
                    \sum\limits_{i=1}^n x_i\ \ge\ \left(\frac1k+\frac{\delta_k}{129k}\right)m .
\end{equation}
For Algorithm~2 a realized slack $\sigma_i$ can be negative. In Section~\ref{sec:sampling} we show that its conditional mean is nonnegative and that the expected total error $\Lambda$ is at most $6k$ for every $n$.

\paragraph{Proof strategy for Proposition~\ref{prop:struct}.}
Work in the finite-dimensional real space $L^2$ of the independent proposal coins, identifying functions that agree almost surely. Write $\ip{Y}{Y'}=\E[YY']$ and $\norm{Y}^2=\E[Y^2]$. First we show that a low-dimensional space cannot account for nearly all of $\sum_v\norm{I_v}^2=k\sum\limits_{i=1}^n x_i$ when $\Lambda$ is small. Next we extract directions that detect both this residual variation and the effect of forbidding selected proposals. Finally we show that on an edge with a substantial residual component, forbidding some late proposals forces a fluctuation of the entire hit count. This fluctuation contributes to $\D$.

\section{How much of the occupation can lie in a small subspace?}\label{sec:spread}

For an orthogonal projection $P$ whose range contains the constant function $\mathbf 1$, let
\[
                      \mathcal E_P(t)=\sum_{v\in V}\norm{P I_v(t)}^2 .
\]
Including the constants lets us treat means and fluctuations together. The full space has terminal energy $k\sum\limits_{i=1}^n x_i$. A space of small dimension loses a fixed amount per expected acceptance, up to the update error.

\begin{lemma}[Projection estimate]\label{lem:projection}
If $\operatorname{rank}P=d+1$ and $P\mathbf 1=\mathbf 1$, then
\begin{equation}\label{eq:projection}
       \mathcal E_P(n)\le (k-1/10)\sum\limits_{i=1}^n x_i+101kd+6k\Lambda .
\end{equation}
The choice of $P$ may depend on the entire family of terminal occupation indicators.
\end{lemma}

\begin{proof}
Write $\eta_i=(B_i-b_i)F_i$. Conditional on all coins up to time $i-1$, this variable has mean zero. Consequently the $\eta_i$ are mutually orthogonal and orthogonal to constants. Also $\norm{\eta_i}^2=b_i(1-b_i)q_i\le b_i$. Applying Bessel's inequality to each of the $d$ nonconstant vectors of an orthonormal basis containing $\mathbf 1$ gives
\begin{equation}\label{eq:innovation}
                   \sum_{i:b_i>0}\frac{\norm{P\eta_i}^2}{b_i}\le d .
\end{equation}
Indeed, one may normalize the nonzero $\eta_i$ to unit length. The denominator $b_i$ only decreases the resulting sum compared with division by $\norm{\eta_i}^2$.

Fix a positive update and drop its subscript. Put $A=PF$, $C=PR$, $Y=P\eta$ and $\lambda=2-kb$. The sum of the old projected indicators on the edge is $\mathbf 1-A+C$. Each of its $k$ vertices gains the same projected increment $bA+Y$. Expanding the squares, and using $\ip{\mathbf 1}{bA+Y}=x$, gives
\begin{align}
 \mathcal E_P(i)-\mathcal E_P(i-1)
 &=2x+b\bigl(2\ip{A}{C}-\lambda\norm{A}^2\bigr) \nonumber\\
 &\quad+2\ip{C+(kb-1)A}{Y}+k\norm{Y}^2 . \label{eq:projectstep}
\end{align}

\paragraph{The predictable increment.}
We have $31/32\le\lambda\le2$. Put $q'=q+3\Delta$. As $F$ and $R$ have disjoint supports and $0\le R\le k-1$,
\begin{equation}\label{eq:FR}
 \ip{F}{R}=0,\qquad \norm{F}^2=q,\qquad
 \norm{R}^2\le(k-1)(\gamma q+\Delta)
          \le (k-1)\frac{33}{64}\lambda q'.
\end{equation}
For the last inequality use $\gamma=33/32-kb\le(33/64)\lambda$ and $3(33/64)\lambda\ge1$.

The projected correlation $\ip{A}{C}$ need not vanish. Its negative is exactly the correlation of the two discarded components $A'=F-A$ and $C'=R-C$. Splitting the cross term between the two spaces gives
\begin{align*}
 2\ip{A}{C}
   &=\tfrac32\ip{A}{C}-\tfrac12\ip{A'}{C'}\\
   &\le \lambda\norm{A}^2+\frac9{16\lambda}\norm{C}^2
             +\tfrac14\norm{A'}^2+\tfrac14\norm{C'}^2 .
\end{align*}
Since $9/(16\lambda)\ge1/4$, orthogonality and~\eqref{eq:FR} now yield
\begin{align}
  2\ip{A}{C}-\lambda\norm{A}^2
  &\le \tfrac14\norm{F}^2+\frac9{16\lambda}\norm{R}^2 \nonumber\\
  &\le \left(\frac14+\frac{297}{1024}(k-1)\right)q'
   \le (k-2-1/8)q'.\label{eq:drift}
\end{align}
The last comparison holds at $k=3$ and the right-hand coefficient grows faster in $k$. This is where the argument uses the distinction between graphs and higher rank. At $k=2$ the right-hand coefficient would be negative.

\paragraph{The innovation.}
The bound $|kb-1|\le1$ and orthogonality before projection imply
\[
 \norm{C+(kb-1)A}^2\le \norm{R}^2+(kb-1)^2q\le2kq'.
\]
Young's inequality with coefficient $b/(100k)$ therefore gives
\[
  2\ip{C+(kb-1)A}{Y}\le bq'/50+100k\norm{Y}^2/b .
\]
In~\eqref{eq:projectstep} the coefficient of $x=bq$ is at most $2+(k-2-1/8)+1/50\le k-1/10$. The terms containing $\Delta$ are at most $6k\Delta$ since $b\le1/2$. The remaining terms are at most $101k\norm{Y}^2/b$. A zero-rate step makes no change. Summing and applying~\eqref{eq:innovation} proves the lemma.
\end{proof}

\subsection{Residual directions}

The purpose of the dimension term in~\eqref{eq:projection} is to let us remove every direction in which too many occupation indicators have large coordinates. We use the constants
\[
                     D_0=10^4k^2,\qquad C_0=D_0+k^2 .
\]
The $k^2$ term will account for an additional family of directions in Section~\ref{sec:directions}.

\begin{lemma}\label{lem:residual}
There are mean-zero functions $g_v$ for $v\in U$ with $\norm{g_v}\le1$ and $\ip{I_v}{g_v}=\norm{g_v}^2$ such that
\begin{align}
 \sum_{v\in U}\norm{g_v}^2
   &\ge m-\D-(k-1/20)\sum\limits_{i=1}^n x_i-6k\Lambda,\label{eq:mass}\\
 \sum_{v\in U}\ip{Z}{g_v}^2 &\le D_0\norm{Z}^2
                   \qquad\text{for every } Z\in L^2.\label{eq:besselres}
\end{align}
\end{lemma}

\begin{proof}
Begin with the span of $\mathbf 1$. While there is a unit vector $y$ perpendicular to the current span satisfying $\sum_{v\in U}\ip{I_v}{y}^2>D_0$, add it to the orthonormal family. If $d$ vectors are added, Bessel's inequality gives
\[
 dD_0\le\sum_{v\in U}\norm{I_v}^2=\sum_{v\in U}z_v\le k\sum\limits_{i=1}^n x_i .
\]
Let $P$ project onto the final span and set $g_v=(\mathrm{Id}-P)I_v$. The stopping criterion applied to the component of $Z$ perpendicular to the span proves~\eqref{eq:besselres}. By~\eqref{eq:bases} and Lemma~\ref{lem:projection},
\[
 \sum_{v\in U}\norm{g_v}^2
 \ge m-\D-\mathcal E_P(n)
 \ge m-\D-(k-1/10)\sum\limits_{i=1}^n x_i-101kd-6k\Lambda .
\]
Since $101kd\le(101/10^4)\sum\limits_{i=1}^n x_i\le (1/20)\sum\limits_{i=1}^n x_i$, this implies~\eqref{eq:mass}.
\end{proof}

\section{Local tests and short partner lists}\label{sec:directions}

Suppose we can change the expected hit count on a subset $S$ of an optimum edge $f$ by conditioning on a few proposal outcomes. The remaining vertices of $f$ may offset this change exactly. To prevent such cancellation we will give each vertex a score that also measures how much its occupation can increase under the conditioning we use.

\subsection{Forbidding proposals}

For a set of indices $J\subseteq[n]$, let
\[
 E_J=\{B_i=0\text{ for all }i\in J\},\qquad
 p_J=\Pp(E_J),\qquad L_J=\ind_{E_J}-p_J .
\]
For $v\in U$ write $f(v)$ for its unique edge in $O$ and set
\[
                 \mathcal J_v=\{i:e_i\cap f(v)\ne\varnothing\}.
\]
Choose $J_v\subseteq\mathcal J_v$ maximizing $\ip{I_v}{L_{J_v}}$ and put $h_v=L_{J_v}$. The empty set is an available choice. The sign matters here. We need to control positive responses of the omitted vertices when the vertices in $S$ respond negatively.

\begin{lemma}[Local tests]\label{lem:tests}
For every $Z\in L^2$,
\[
                    \sum_{v\in U}\ip{Z}{h_v}^2\le k^2\norm{Z}^2 .
\]
\end{lemma}
\begin{proof}
Independence and a union bound give
\begin{equation}\label{eq:cov}
 0\le\ip{L_J}{L_K}
  =p_Jp_{K\setminus J}(1-p_{J\cap K})
  \le p_J\sum_{i\in J\cap K} b_i .
\end{equation}
Every index $i$ belongs to at most $k^2$ of the $J_v$, since $e_i$ meets at most $k$ disjoint comparison edges, each with $k$ vertices. Thus
\[
 \sum_{u\in U}\ip{h_v}{h_u}
   \le k^2p_{J_v}\sum_{i\in J_v} b_i\le k^2 ,
\]
where $p_J\le\exp(-\sum_{i\in J}b_i)$. For any coefficients $a_v$, the nonnegative entries and the row sum bound give
\[
 \left\|\sum_{v\in U}a_v h_v\right\|^2
 \le\frac12\sum_{v,u\in U}(a_v^2+a_u^2)\ip{h_v}{h_u}
 \le k^2\sum_{v\in U}a_v^2.
\]
Take $a_v=\ip{Z}{h_v}$ and apply Cauchy--Schwarz to $\ip{Z}{\sum_v a_v h_v}$.
\end{proof}

For each $v\in U$ choose $y_v$ from $\{g_v,h_v\}$ to maximize its inner product with $I_v$, and define the \emph{score}
\[
                    a_v=\ip{I_v}{y_v}.
\]
Each $y_v$ has mean zero and norm at most one. In particular $0\le a_v\le\sqrt{z_v}\le1$. The two families give the following bounds.
\begin{align}
 \sum_{v\in U}a_v
 &\ge m-\D-(k-1/20)\sum\limits_{i=1}^n x_i-6k\Lambda,\label{eq:score}\\
 \sum_{v\in U}\ip{Z}{y_v}^2&\le C_0\norm{Z}^2
                              \qquad (Z\in L^2),\label{eq:ybound}\\
 \ip{I_v}{L_J}&\le a_v
              \qquad (v\in U,\ J\subseteq\mathcal J_v).\label{eq:test}
\end{align}
Indeed~\eqref{eq:score} follows from~\eqref{eq:mass}. For~\eqref{eq:ybound} bound each summand by the sum of the corresponding squares for $g_v$ and $h_v$. The last property follows from the choices of $J_v$ and $y_v$.

\subsection{Controlling all prefixes at once}

An arrival on which $N_i$ is close to one has almost no variation in its total occupation. If one of its vertices has a substantial coordinate in direction $y_v$, some other vertex must help cancel that coordinate. We need to limit how many vertices can ever do this, over all times simultaneously.

For $v\in U$ and $u\in V$, let
\[
 c_{vu}(t)=\ip{I_u(t)}{y_v},\qquad
 \mathcal P_v(a)=\left\{u\in V\setminus\{v\}:
             \max_{0\le t\le n}|c_{vu}(t)|\ge \frac{a}{4k}\right\}.
\]
Call $\mathcal P_v(a)$ the partner list of $v$ at level $a$. To measure its size at every level with one quantity, define
\[
             K_v=\sum_{u\in V}\max_{0\le t\le n}|c_{vu}(t)|^4 .
\]

\begin{lemma}[Maximal fourth moments]\label{lem:partners}
For every $a>0$,
\begin{equation}\label{eq:partners}
     |\mathcal P_v(a)|\left(\frac{a}{4k}\right)^4\le K_v,
     \qquad \sum_{v\in U}K_v\le 4C_0 k\sum\limits_{i=1}^n x_i .
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows from the definition. For the second, fix $u,v$ and abbreviate $c_{vu}(t)$ by $c_t$. Let $D_{iu}=I_u(i)-I_u(i-1)$. For fixed $u$ these indicators have disjoint supports, since $u$ can become occupied only once. Telescoping the \emph{squares} of the correlations gives
\[
 c_t^2=\sum_{i=1}^t (c_i+c_{i-1})(c_i-c_{i-1})
      =\left\langle\sum_{i=1}^t(c_i+c_{i-1})D_{iu},\,y_v\right\rangle .
\]
Cauchy--Schwarz and orthogonality of the increments yield
\[
        \max_t |c_t|^4
        \le\sum_{i=1}^n (c_i+c_{i-1})^2\,\E D_{iu}.
\]
The right side is independent of the maximizing time. For each $i,u$, summing the squared coefficient over $v$ gives at most $4C_0$ by~\eqref{eq:ybound} applied to $I_u(i)+I_u(i-1)$. Finally $\sum_{u,i}\E D_{iu}=\sum_u z_u=k\sum\limits_{i=1}^n x_i$.
\end{proof}

The list may contain a vertex that appears with $v$ on an unbounded number of different edges. In the next section we account for all these occurrences using just one number per pair.

\section{A fluctuation on a final interval}\label{sec:local}

For distinct $v,u$, define the pair mass and its prefix version by
\[
       \pi_{vu}=\sum_{i:\,v,u\in e_i}x_i,\qquad
       \pi_{vu}^{<i}=\sum_{j<i:\,v,u\in e_j}x_j .
\]
The events of accepting different edges through the pair are disjoint. Thus $\pi_{vu}$ is the probability that one accepted edge occupies both vertices. For any $i$ with $b_i>0$ and $v,u\in e_i$, we have
\begin{equation}\label{eq:pair}
 \pi_{vu}^{<i}\le \Pp(I_v(i-1)=I_u(i-1)=1)
             \le r_i\le(1+\alpha)q_i+\Delta_i .
\end{equation}
The second inequality holds because two occupied vertices force $R_i\ge1$.

There are two ways to control the contribution of a pair. A pair of small total mass can be counted in its entirety. For a pair of large mass we use the fact that late in the sequence most of its mass has already arrived. Equation~\eqref{eq:pair} then forces a lower bound on the free probability at any further positive step through the pair. The following lemma makes this dichotomy precise.

\subsection{The final interval}

For $0<\ell\le1$ put $p(\ell)=\exp[-2(1+4k/\ell)]$. This lower bound on the probability of our conditioning event determines how small the discarded pair masses must be.

\begin{lemma}[Forbidding late proposals]\label{lem:interval}
Let $f\in O$, $\varnothing\ne S\subseteq f$, and $0<a\le1$ with $a_v\ge a$ for all $v\in S$. Suppose $0<\ell\le a^2/(64k)$ and
\begin{align}
 \Delta_i&\le \ell/8 \quad\text{whenever }e_i\cap f\ne\varnothing,\label{eq:errlocal}\\
 \sum_{\substack{u\in\mathcal P_v(a)\\\pi_{vu}<\ell}}\pi_{vu}
     &\le \frac{\ell p(\ell)}{8k}\quad\text{for every }v\in S.\label{eq:separate}
\end{align}
There exists a set $J$ of indices, all meeting $S$, for which $p_J\ge p(\ell)$ and
\begin{equation}\label{eq:interval}
                \sum_{v\in S}\ip{I_v}{L_J}\le -\ell p(\ell)/4 .
\end{equation}
\end{lemma}

\begin{proof}
For $v\in S$ let $T_v(t)=z_v-z_v(t)$ be its remaining load after step $t$. Since $z_v\ge a_v^2\ge a^2$, there exists a largest $j\in[n]$ for which some $v\in S$ has $T_v(j-1)\ge\ell/2$. By this choice $e_j$ meets $S$ and
\begin{equation}\label{eq:cut}
 \sum_{v\in S}T_v(j-1)\ge\ell/2,\qquad
 T_v(j)<\ell/2\quad\text{for every }v\in S.
\end{equation}
We isolate the crossing arrival $j$ because its load increment can be arbitrarily large relative to $\ell$. Figure~\ref{fig:interval} illustrates this cut.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.28cm,y=2.75cm,font=\small]
\fill[wash] (3.5,0) rectangle (7.38,1.01);
\draw[rulegray] (0,0)--(7.38,0);
\draw[rulegray] (0,0)--(0,1);
\draw[ink,densely dashed] (0,.5)--(7.38,.5);
\node[left] at (0,.5) {$1/2$};
\node[left] at (0,1) {$1$};
\node[left] at (0,0) {$0$};
\foreach \t in {0,...,7} {
 \draw[rulegray] (\t,0)--(\t,-.03);
 \node[below] at (\t,-.03) {$\t$};}
\draw[link,very thick] plot[mark=*,mark size=1.7pt] coordinates
 {(0,.86) (1,.76) (2,.40) (3,.28) (4,.28) (5,.19) (6,.19) (7,0)};
\draw[accent,very thick,dashed] plot[mark=square*,mark size=1.8pt] coordinates
 {(0,.71) (1,.71) (2,.71) (3,.71) (4,.21) (5,.21) (6,0) (7,0)};
\draw[ink,thin] (3.5,0)--(3.5,1.01);
\node[ink,anchor=west] at (3.58,.887) {Crossing step $j=t_0+4$};
\node[anchor=west,link] at (7.55,.74) {$T_v(t)/\ell$};
\draw[link,very thick] (7.56,.61)--(8.53,.61);
\fill[link] (8.045,.61) circle (1.7pt);
\node[anchor=west,accent] at (7.55,.36) {$T_u(t)/\ell$};
\draw[accent,very thick,dashed] (7.56,.23)--(8.53,.23);
\fill[accent] (8.045,.23) ++(-1.8pt,-1.8pt) rectangle ++(3.6pt,3.6pt);
\node[anchor=west] at (7.36,-.11) {$t-t_0$};
\end{tikzpicture}
\caption{Choosing the cut for $S=\{u,v\}$. The plot shows a possible pattern of remaining loads over a final interval starting at time $t_0$. Vertex $v$ crosses below $\ell/2$ at $t_0+2$ and $u$ at $t_0+4$. Just before $j=t_0+4$ the remaining load of $u$ is $0.71\ell$. Immediately afterwards both loads are below $\ell/2$.}
\label{fig:interval}
\end{figure}

\paragraph{A late step of low free probability needs a partner.}
Fix $i>j$ with $v\in S\cap e_i$, $x_i>0$ and $q_i<\ell/4$. Since $I_v-I_v(i-1)$ is an indicator of mean $T_v(i-1)<\ell/2$,
\[
 c_{vv}(i-1)\ \ge\ a_v-\sqrt{\ell/2}\ \ge\ 3a/4.
\]
On the other hand, by~\eqref{eq:rcontrol} and~\eqref{eq:errlocal},
\begin{align*}
 \norm{N_i-1}^2
 &= q_i+\E R_i^2
 \le q_i+(k-1)\big((1+\alpha)q_i+\Delta_i\big)\\
 &\le 2k(q_i+3\Delta_i)\le \tfrac54 k\ell\le a^2/16 .
\end{align*}
Because $y_v$ has mean zero, $\big|\sum_{u\in e_i}c_{vu}(i-1)\big|=|\ip{N_i-1}{y_v}|\le a/4$. The other $k-1$ coordinates sum to at most $-a/2$. At least one of them has magnitude at least $a/(2(k-1))$, giving a partner $u\in e_i\cap\mathcal P_v(a)$.

\paragraph{This partner has mass below the cutoff.}
The pair can receive at most $T_v(i-1)$ additional mass, counting the current step. If $\pi_{vu}\ge\ell$, we would have $\pi_{vu}^{<i}>\ell/2$. But~\eqref{eq:pair} gives
\[
            \pi_{vu}^{<i}\le(1+\alpha)\ell/4+\ell/8<\ell/2 .
\]
For each $v\in S$, the total $x_i$ of the steps just considered is therefore at most $\ell p(\ell)/(8k)$ by~\eqref{eq:separate}. This estimate counts all completions of each listed pair together.

\paragraph{The event.}
Set
\[
 J=\{j\}\cup\{i>j:e_i\cap S\ne\varnothing,\ q_i\ge\ell/4\}.
\]
The set $J$ is deterministic for a fixed schedule. Its total proposal probability satisfies
\[
 \sum_{i\in J}b_i
 \le 1+\frac4\ell\sum_{i:\,e_i\cap S\ne\varnothing} x_i
 \le 1+4k/\ell ,
\]
because each vertex gains at most one unit of expected load. Since $b_i\le1/2$ and $\ln(1-b_i)\ge-2b_i$, independence implies $p_J\ge p(\ell)$.

The event $E_J$ leaves the law before $j$ unchanged because $J\subseteq\{j,\ldots,n\}$. On $E_J$ every success meeting $S$ from step $j$ onward must occur at a step with $i>j$ and $q_i<\ell/4$. For a fixed $v\in S$, the unnormalized expectation of its remaining gain on $E_J$ is bounded by the sum of the original success probabilities at those steps. Thus
\begin{align*}
 \sum_{v\in S}\ip{I_v}{L_J}
 &=\sum_{v\in S}\E[(I_v-I_v(j-1))\ind_{E_J}]
       -p_J\sum_{v\in S} T_v(j-1)\\
 &\le |S|\frac{\ell p(\ell)}{8k}-p_J\frac\ell2
 \le -\frac{\ell p(\ell)}4 .
\end{align*}
This comparison does not require any independence between a late success and $E_J$.
\end{proof}

\subsection{Choosing the two scales}\label{sec:scales}

We now prove that the fluctuation in Lemma~\ref{lem:interval} has a cost bounded below independently of the input, once a comparison edge has a high score and a bounded total $K_v$. Define its local error by
\[
          e(f)=\E(H_f-1)^2+\sum_{i:\,e_i\cap f\ne\varnothing}\Delta_i .
\]
Since $(H_f-1)^2\le k|H_f-1|$ and each arrival meets at most $k$ members of $O$,
\begin{equation}\label{eq:localcost}
                 \sum_{f\in O}e(f)\le k(\D+\Lambda).
\end{equation}

\begin{lemma}[Cost of a large score]\label{lem:cost}
Fix $0<b\le1$ and $K>0$. There exists $d=d(k,b,K)>0$ such that every $f\in O$ satisfying
\[
              \max_{v\in f}a_v\ge b,\qquad \sum_{v\in f}K_v\le K
\]
has $e(f)\ge d$.
\end{lemma}

\begin{proof}
There are two finite lists on which we need gaps. The first consists of pair masses. The second consists of scores of vertices on $f$. We choose the rule for gaps in pair masses first, so that we know how small the omitted scores must be.

\paragraph{A gap among pair masses.}
For any fixed $0<a\le b$, let
\[
 M=\left\lceil K(4k/a)^4\right\rceil,\qquad
 \ell_0=\frac{a^2}{64k},\qquad
 \ell_{j+1}=\frac{\ell_j p(\ell_j)}{8k(M+1)}
                        \quad(0\le j\le M).
\]
By Lemma~\ref{lem:partners}, there are at most $M$ listed pairs $(v,u)$ with $v\in f$ and $u\in\mathcal P_v(a)$. One of the $M+1$ disjoint open intervals $(\ell_{j+1},\ell_j)$ contains no listed pair mass. With $\ell=\ell_j$, every listed pair of mass strictly less than $\ell$ has mass at most $\ell_{j+1}$. Hence~\eqref{eq:separate} holds for every $v\in f$. Regardless of which interval works, we have
\begin{equation}\label{eq:G}
           \ell p(\ell)\ge G(a),\qquad
           G(a)=\min_{0\le j\le M}\ell_j p(\ell_j)>0 .
\end{equation}
This number depends only on $k,K,a$. The factor $p(\ell_j)$ in the recursion is important because the detectable change in~\eqref{eq:interval} is proportional to the probability of the conditioning event.

\paragraph{A gap among scores.}
Put $a^{(0)}=b$ and define $a^{(j+1)}=G(a^{(j)})/(8k)$ for $0\le j<k$. These thresholds strictly decrease. Since at least one vertex of $f$ has score at least $b$, at most $k-1$ scores lie below $b$. For some $j<k$ the interval $(a^{(j+1)},a^{(j)})$ contains no score on $f$. Set
\[
 a=a^{(j)},\qquad S=\{v\in f:a_v\ge a\},\qquad
 d_0=\min_{0\le j<k}G(a^{(j)}).
\]
Then $S$ is nonempty and every omitted vertex has score at most $G(a)/(8k)$. Choose $\ell$ using the pair gap at this $a$.

\paragraph{Transferring the fluctuation to the whole edge.}
If an incident $\Delta_i$ exceeds $\ell/8$, we have $e(f)\ge d_0/8$. Otherwise Lemma~\ref{lem:interval} applies. For its set $J$ we have $J\subseteq\mathcal J_v$ for every $v\in f$, including the omitted vertices. Therefore~\eqref{eq:test} and~\eqref{eq:interval} give
\[
 \ip{H_f-1}{L_J}
 \le -\frac{\ell p(\ell)}4+\sum_{v\in f\setminus S}a_v
 \le -\frac{G(a)}8\le-\frac{d_0}8 .
\]
As $\norm{L_J}\le1$, Cauchy--Schwarz implies $\E(H_f-1)^2\ge(d_0/8)^2$. We can take $d=\min\{d_0/8,(d_0/8)^2\}$.
\end{proof}

\subsection{Proof of the structural inequality}

\begin{proof}[Proof of Proposition~\ref{prop:struct}]
Choose
\[
             b=\frac1{100k^2},\qquad K=400k^2 C_0 ,
\]
and let $d$ be the constant from Lemma~\ref{lem:cost}. For every comparison edge,
\begin{equation}\label{eq:charge}
        \sum_{v\in f}a_v
        \le kb+\frac{k}{K}\sum_{v\in f}K_v+\frac{k}{d}\,e(f).
\end{equation}
Indeed, the first term suffices if all scores are below $b$. The second suffices if the sum of the $K_v$ exceeds $K$, because the scores are at most one. In every other case the third term suffices by Lemma~\ref{lem:cost}.

Write $A_*=\sum_{v\in U}a_v$. Summing~\eqref{eq:charge} and using~\eqref{eq:partners}, \eqref{eq:localcost} and $m\le k\sum\limits_{i=1}^n x_i+\D$ yields
\[
 A_*\le kb m+\frac{4C_0k^2}{K}\sum\limits_{i=1}^n x_i+\frac{k^2}{d}(\D+\Lambda)
      \le \frac{1}{50}\sum\limits_{i=1}^n x_i+\D+\frac{k^2}{d}(\D+\Lambda).
\]
Conversely, \eqref{eq:score} and $m\ge k\sum\limits_{i=1}^n x_i-\D$ give
\[
                       A_*\ge \frac{1}{20}\sum\limits_{i=1}^n x_i-2\D-6k\Lambda .
\]
Comparing the two inequalities gives $(1/100)\sum\limits_{i=1}^n x_i\le(3+6k+k^2/d)(\D+\Lambda)$. Using $m\le k\sum\limits_{i=1}^n x_i+\D$ once more proves the assertion with
\begin{equation}\label{eq:delta}
                  \delta_k=\frac1{1+100k(3+6k+k^2/d)} .
\end{equation}
\end{proof}

The $k$ candidate scores $a^{(j)}$ each determine a finite list of pair thresholds. The gaps used can vary with the edge, but the minima over these lists, and hence $\delta_k$, depend only on $k$.

\section{A polynomial-time algorithm}\label{sec:sampling}

Algorithm~1 uses the ratio $r_i/q_i$. Estimating this ratio to small relative error may require many samples when the free probability is tiny. To preserve the slack in~\eqref{eq:convert} it suffices to control the bias in one direction. The additional one in the denominator below provides exactly that estimate, including when no simulation sees a free edge.

\subsection{Simulation with stored probabilities}

Use independent random bits for planning and for playing the matching. The planner sees the input and its own past, and never observes the played matching. Pad short edges as before and discard repeated padded edges, keeping the first occurrence. This can be done online, preserves the optimum and gives a simple $k$-uniform sequence. In this section $i$ counts retained arrivals. Let
\[
                d_{\rm bits}=\lceil\log_2(64k)\rceil,\qquad
                G=2^{d_{\rm bits}} .
\]

\begin{center}
\begin{minipage}{.96\linewidth}
\hrule\vspace{5pt}
\textbf{Algorithm 2. Sampled proposals}\enspace On arrival of $e_i$,
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em]
\item Run $T=i^3$ fresh independent simulations of the first $i-1$ steps. Start each simulation empty and use the stored rates $b_1,\ldots,b_{i-1}$. Each proposal uses a fresh coin. No simulation re-estimates a rate.
\item For each simulation $t$, count the occupied vertices $N^{(t)}$ of $e_i$. Form
\[
 C=\sum_{t=1}^T\ind_{\{N^{(t)}=0\}},\qquad
 U'=\sum_{t=1}^T (N^{(t)}-1)_+ .
\]
\item Compute and store
\begin{equation}\label{eq:sample}
 z=\frac{U'}{C+1},\qquad
 \widetilde b=\frac1k\pos{1+h-z},\qquad
 b_i=\frac{\lceil G\widetilde b\rceil}{G}.
\end{equation}
\item In the played matching, propose independently with probability $b_i$ and accept on a proposal if $e_i$ is free.
\end{enumerate}
\vspace{2pt}\hrule
\end{minipage}
\end{center}

Rounding increases $kb_i$ over $k\widetilde b$ by at most $k/G\le1/64$. Hence $kb_i\le1+\alpha$, and $\widetilde b=0$ implies $b_i=0$. On a fixed input, conditioning on all planning randomness leaves the played coins independent with the prescribed rates. Thus Proposition~\ref{prop:struct} applies to each realized schedule. Denote expectation over the planner by $\E_{\pl}$, so that the expected size returned by Algorithm~2 is $\E_{\pl}\bigl[\sum\limits_{i=1}^n x_i\bigr]$.

\subsection{A one-sided estimate without a lower bound on the free probability}

Condition on all planning decisions strictly before step $i$. Now $q=q_i$ and $r=r_i$ are fixed. Expectations in the next two lemmas are over the fresh simulations at this step.

\begin{lemma}\label{lem:plusone}
For every function $g$ on the nonnegative integers,
\[
             q\,\E[U'g(C+1)]=r\,\E[Cg(C)] .
\]
Consequently $q\,\E z\le r$ and $\E\sigma_i\ge0$.
\end{lemma}
\begin{proof}
Let $C_{-t}$ count free copies other than $t$, and write $F^{(t)}$ and $R^{(t)}$ for the free indicator and excess in copy $t$. Whenever $R^{(t)}>0$, the copy is not free, so $C=C_{-t}$. Whenever $F^{(t)}=1$, we have $C=C_{-t}+1$. Independence of the copies yields
\begin{align*}
 \E[R^{(t)}g(C+1)]&=r\,\E[g(C_{-t}+1)],\\
 \E[F^{(t)}g(C)]&=q\,\E[g(C_{-t}+1)].
\end{align*}
Summing over $t$ gives the identity. Take $g(c)=1/c$ for $c>0$ and $g(0)=0$ to get $q\,\E z=r\,\Pp(C>0)\le r$. Since $kb_i\ge 1+h-z$,
\[
        \E\sigma_i=r+kq\,\E b_i-(1+h)q\ge r-q\,\E z\ge0 .
\]
\end{proof}

Taking expectations of~\eqref{eq:convert} and using the tower property gives
\begin{equation}\label{eq:samplebaseline}
                 \E_{\pl}\D\le129\biggl(k\E_{\pl}\Bigl[\sum\limits_{i=1}^n x_i\Bigr]-m\biggr).
\end{equation}
No lower bound on $q_i$ is needed. Inequality~\eqref{eq:samplebaseline} holds for any positive sample count.

\begin{lemma}\label{lem:sampleerror}
For $T$ simulations at step $i$, $\E\Delta_i\le(k+3)/\sqrt T$. In particular Algorithm~2 satisfies $\E_{\pl}\Lambda\le6k$.
\end{lemma}
\begin{proof}
Put $\widehat q=C/T$ and $\widehat r=U'/T$. When $b_i>0$, we have $z<1+h<2$ and $\gamma_i=1+\alpha-kb_i\ge z$ by the rounding bound. Using $\widehat r=z(\widehat q+1/T)$ gives
\[
 \Delta_i\le\pos{r-zq}
         \le |r-\widehat r|+2\bigl(|\widehat q-q|+1/T\bigr).
\]
The last bound also holds when $b_i=0$, since then $\Delta_i=0$. The copies are independent, and each excess lies between zero and $k-1$. The standard deviations of the two sample means are therefore at most $(k-1)/\sqrt T$ and $1/\sqrt T$, respectively. Each bounds the corresponding mean absolute error, proving the first assertion. Finally,
\[
 \E_{\pl}\Lambda\le(k+3)\sum_{i\ge1}i^{-3/2}
          \le3(k+3)\le6k ,
\]
using $1+\int_1^\infty x^{-3/2}\,dx=3$.
\end{proof}

\subsection{Removing the additive loss}

\begin{proof}[Proof of Theorem~\ref{thm:gain}]
Take $O$ to be a maximum matching after preprocessing, and suppose $m\ge1$. Put $m_*=\lceil12k/\delta_k\rceil$. If $m\ge m_*$, Proposition~\ref{prop:struct} and Lemma~\ref{lem:sampleerror} imply
\[
                 \E_{\pl}\D\ge\delta_k m-6k\ge\delta_k m/2 .
\]

For smaller $m$, fix any realized schedule. Simplicity bounds the number of arrivals contained in $U$ by $\binom{km}{k}$, regardless of $n$. Since $b_i\le1/2$ and proposals are independent, the probability of no proposal on these edges is at least $2^{-\binom{km}{k}}$. On that event either the matching is empty, in which case all $m$ comparison edges have been missed, or a vertex outside $U$ is occupied. In both cases
\[
              \sum_{f\in O}|H_f-1|+\sum_{v\notin U} I_v\ge1 .
\]
Its expectation is $\D$. Thus, for $1\le m<m_*$,
\[
                   \E_{\pl}\D\ge 2^{-\binom{km_*}{k}}\,m/m_* .
\]
Since $m_*$ depends only on $k$, combining the two cases with~\eqref{eq:samplebaseline} gives the uniform gain
\begin{equation}\label{eq:epsilon}
 \eps_k=\frac1{129k}
 \min\left\{\frac{\delta_k}{2},\frac{2^{-\binom{km_*}{k}}}{m_*}\right\}>0 .
\end{equation}

Neither algorithm needs to compute these constants. With $n$ input arrivals, there are at most $\sum\limits_{i=1}^n i^3(i-1)\le n^5$ simulated proposal trials. A simulation maintains only its current matching and can be discarded before the next simulation. Each trial uses at most $k$ vertex lookups and insertions in addition to drawing a proposal. All probabilities are multiples of $1/G$, where $64k\le G<128k$. The integer cutoff for a uniform draw from $\{0,\ldots,G-1\}$ is
\[
             \left\lceil\frac{G\,(65(C+1)-64U')_+}{64k(C+1)}\right\rceil .
\]
Accept the draw as a proposal if it is strictly below this integer. This uses $d_{\rm bits}$ fair bits. The counts are at most $k n^3$, so the arithmetic uses $O(\log(k+1)+\log(n+1))$ bits. Vertex labels can be indexed online, and private padding can be implicit since a private vertex is always free at its own arrival. Two short padded arrivals are necessarily distinct. These observations give polynomial time in the input length, even when a large upper bound $k$ is supplied in binary.
\end{proof}

\endgroup

\section{An oblivious distribution with nearly as many rounds as parts}\label{sec:adversary}

We turn to the converse bound. This section is independent of the analysis of the algorithms. We first describe the information hidden from the algorithm, then construct a hypergraph realizing those choices.

\subsection{The hidden choice}

Fix integers $q\ge2$ and $T\ge1$. In each round offer $q$ distinct edges sharing a fresh marker vertex. After the choices for the round have been fixed, designate one uniformly random edge the \emph{winner} and call the others \emph{losers}. The designation is independent of earlier designations and all algorithmic randomness. The algorithm may inspect the entire round before deciding and learn its winner immediately afterwards. We require the following two properties on every history.
\begin{enumerate}[label=(\roman*)]
 \item The winner of a round is disjoint from every edge of every later round.
 \item Each loser of a round intersects every edge of every later round.
\end{enumerate}
The edges offered in a round may depend only on earlier designations. All choices in their construction are fixed by deterministic tie-breaking. Equivalently, draw a uniform word in $[q]^T$ in advance and use it to produce the entire input. The distribution is oblivious.

\begin{lemma}\label{lem:game}
Every such distribution has $\OPT=T$ on its support and $\E[\ALG]\le q/(q-1)$ for every randomized algorithm.
\end{lemma}
\begin{proof}
All winners form a matching, and a matching contains at most one edge of each round because of its marker. Moreover a matching contains at most one loser. Conditional on the past and on the algorithm's action in a round, any edge it takes in that round has probability $1-1/q$ of losing. Summing over the rounds gives $(1-1/q)\E[\ALG]=\E[\text{number of accepted losers}]\le1$.
\end{proof}

Tr\"obst and Udwani~\cite[Theorem~3]{TU} use two choices per round. For vertex arrivals, Borst, Kashaev and Koh~\cite[Appendix~D, proof of Theorem~6]{BKK} give an upper bound of $(2-2^{1-k})/k$ using two choices in each of the first $k-1$ rounds. To obtain the leading constant one we need arbitrarily many choices, with $T/k$ close to one. We will prove the following statement.

\begin{proposition}\label{prop:realize}
For each fixed $q\ge2$ and all sufficiently large integers $s$, the hidden-choice process with $T=qs$ rounds can be realized on a finite simple $k_0$-partite $k_0$-uniform hypergraph, where $k_0=(q+5)s+2$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:upper} from Proposition~\ref{prop:realize}]
Choose $q\ge2$ large enough that $7/(q-1)\le\eps$. Set $s=\lfloor(k-2)/(q+5)\rfloor$. For all sufficiently large $k$, Proposition~\ref{prop:realize} applies and $k_0\le k\le(q+6)s$. Give every edge a fresh private vertex in each of $k-k_0$ new parts. By Lemma~\ref{lem:game},
\[
      k\,\frac{\E[\ALG]}{\E[\OPT]}
            \le \frac{k}{(q-1)s}
            \le\frac{q+6}{q-1}=1+\frac7{q-1}\le1+\eps .
\]
The padding preserves every intersection and every disjointness.
\end{proof}

\subsection{Representing past losers by rows}\label{sec:rows}

Set
\[
         T=qs,\qquad N=(q+2)s,\qquad h_t=T+s-t
                       \quad(0\le t\le T).
\]
There are $N$ main parts, $3s$ reserve parts, one marker part and one part supplying a private identifier for each arriving edge. Each edge will use one vertex from each part. The main parts initially have $h_0$ ordinary points apiece. A point is \emph{live} if no winner has used it.

After $t$ rounds maintain a family $\R_t$ of sets of live ordinary points, called rows. A main row consists of the live points of a main part. Each old loser has one additional row, consisting of selected live points of its own edge. Two different rows have at most one point in common. We refer to this property as linearity. At the start only the $N$ main rows exist.

For the next round we seek $q$ pairwise disjoint sets of ordinary points. Each set $M$ must meet each row at most once. Thus it respects the main parts. An ordinary point belonging to many loser rows simultaneously gives an intersection with all their edges. Let
\[
             D_t(M)=\{R\in\R_t:R\cap M=\varnothing\}
\]
be the rows that $M$ misses. We complete $M$ to a candidate edge by using reserve vertices to meet the missed losers. A miss is counted before any such repair. Main rows that were missed need only a fresh filler in the corresponding part.

\paragraph{Updating the rows.}
For a row $R$, let $m_R(t)$ be the number of winners missing it strictly after its creation, through round $t$. For each new loser in round $t+1$, choose $h_{t+1}$ of its ordinary points to form its row, with initial counter zero. We justify the availability of these points below. Remove all ordinary points of the winner from every old row. A winner removes exactly one point from each row it meets and none from each row it misses. Since $h_{t+1}=h_t-1$, at every stage
\begin{equation}\label{eq:rowlength}
                         |R|=h_t+m_R(t).
\end{equation}
Linearity persists because a new row meets each old row at most once, and new rows are disjoint from one another and from the ordinary points of the new winner.

\paragraph{What the reserve must do.}
At birth, a loser has at least $2s$ private reserve vertices if its own construction used at most $s$ positions for repairs. A later candidate missing the loser's row can use one of these vertices to meet that loser. A vertex is retired from this supply precisely when a later winner uses it. A later loser does not acquire the borrowed vertex as part of its own supply.

Two separate bounds are needed. Each candidate must miss at most $s$ rows so that its repairs fit into the reserve parts. Each old row must be missed by winners at most $s$ times so that it retains at least $s$ available vertices in different reserve parts. Under these bounds, a candidate can assign repairs greedily to distinct parts. At the last assignment at most $s-1$ parts are already taken. Different candidates in the same round may borrow the same vertex, since only one will win.

These bounds also justify the row initialization above. Each candidate meets at least $N-s=T+s=h_0$ main rows. It has enough ordinary points to start a row of size $h_{t+1}$ if it loses, and all of them remain live because the ordinary sets in the round are pairwise disjoint.

\subsection{A potential for repeated misses}\label{sec:potential}

A bound on the number of misses per round alone does not protect the reserve. Even one miss in every round can exhaust a particular loser if it is always the same row that is missed. By~\eqref{eq:rowlength} this also creates unusually long rows, making it harder to select the next candidates.

We therefore want to control $\max_R m_R(t)$ using a weighted sum of the rows missed by just the next winner. Suppose a row with counter $m$ has weight $w(m)$, with $w(0)=1$. For the cost of missing this row to equal a fixed fraction of its current weight we need $w(m+1)-w(m)=\beta w(m)$. This gives geometric weights. Taking $\beta=e^{1/2}-1<1$, define
\begin{equation}\label{eq:potential}
      w_R=e^{m_R(t)/2},\qquad \Phi_t=\sum_{R\in\R_t}w_R .
\end{equation}
One term alone gives $m_R(t)\le2\ln\Phi_t$. If $M$ is the ordinary set of the next winner, we have the exact update
\begin{equation}\label{eq:potentialstep}
       \Phi_{t+1}=\Phi_t+\beta\sum_{R\in D_t(M)}w_R+(q-1).
\end{equation}
The last term comes from the new loser rows. We bound the cardinality of $D_t(M)$ and its weight for \emph{each} candidate. This ensures the potential bound survives every choice of winner.

\subsection{Finding the candidates}

We use the following offline packing fact. Edges here are indexed, so identical singleton edges are permitted. A family is linear if two distinct indexed edges have at most one common vertex.

\begin{lemma}[Weighted packing]\label{lem:packing}
Fix an integer $r\ge1$ and $0<c\le1/4$. For all sufficiently large integers $D$, every finite linear hypergraph of rank at most $r$ and maximum degree at most $D$, with nonnegative edge weights $w_e$, has a matching $M$ satisfying
\[
                    \sum_{e\in M}w_e\ \ge\
                       \frac{1-4c}{D}\sum_e w_e .
\]
\end{lemma}

Appendix~\ref{app:packing} gives a direct proof. We apply the lemma to a dual hypergraph in which the rows are vertices and each live point represents the edge of rows containing it. A matching in this dual is precisely a set of points meeting each row at most once.

\begin{lemma}[Simultaneous control of misses]\label{lem:many}
Let $\R$ be a nonempty linear family of $L$ rows, each of size between $h$ and $h+2as$, where $h\ge s$ and $0<c\le a\le1/4$. Assume
\[
                    q\le as,\qquad L\le ras
\]
and that $s$ is at least the threshold in Lemma~\ref{lem:packing} for $r,c$. Give row $R$ a positive weight $w_R$ and put $\Phi=\sum_R w_R$. There exist $q$ pairwise disjoint point sets $M$, each meeting every row at most once, such that for each of them
\begin{equation}\label{eq:balanced}
     |D(M)|\le16aL,\qquad \sum_{R\in D(M)} w_R\le16a\Phi ,
\end{equation}
where $D(M)$ is the set of missed rows.
\end{lemma}

\begin{proof}
Construct the sets successively. Temporarily omit points already used in this round, losing at most $q$ points per row. Also omit every point that belongs to more than $r$ rows. Each row loses at most $L/r$ points to this second operation. Indeed each such point on the row belongs to at least $r$ other rows, and by linearity these other rows are distinct for different points.

Let $D$ be the maximum row size before either omission. The surviving dual edges have size at most $r$, and their hypergraph is linear since two points shared by two different rows would violate linearity of the rows. Each dual degree lies between
\[
                  h-q-L/r\ \ge\ D-4as\ \ge\ (1-4a)D
                  \quad\text{and}\quad D .
\]
For arbitrary nonnegative row weights $u_R$, give each surviving point weight $\sum_{R\ni x}u_R$. The sum of all point weights is at least $(1-4a)D\sum_R u_R$. Lemma~\ref{lem:packing} produces a matching of weight at least
\[
              (1-4c)(1-4a)\sum_R u_R\ \ge\ (1-8a)\sum_R u_R .
\]
The matching counts each covered row exactly once. Hence the missed $u$-weight is at most $8a\sum_R u_R$. Choose
\[
                         u_R=\frac1L+\frac{w_R}{\Phi}.
\]
The sum of these weights is two. Each of the two nonnegative contributions to the missed weight is at most $16a$, which gives~\eqref{eq:balanced}. The construction remains available until all $q$ sets have been chosen.
\end{proof}

\subsection{Closing the induction}

\begin{proof}[Proof of Proposition~\ref{prop:realize}]
At every stage the number of rows satisfies
\[
       N\le L_t=|\R_t|=N+(q-1)t\le Hs,\qquad H=(q+1)(q+2).
\]
Suppose $\ln\Phi_t\le a_t s$. Then all row lengths are in $[h_t,h_t+2a_t s]$, and Lemma~\ref{lem:many} suggests that the next increment in $\ln\Phi_t$ can be bounded by a constant times $a_t$. Thus we want $s(a_{t+1}-a_t)$ to be a sufficiently large multiple of $a_t$, while keeping $16a_t H\le1$ for all $T$ rounds. This motivates the choice
\[
          c=\frac{e^{-20q}}{16H},\qquad
          a_t=c\,e^{20t/s},\qquad r=\lceil H/c\rceil .
\]
These parameters satisfy $c\le a_t\le1/(16H)$ and $L_t\le ra_t s$. Take $s$ large enough that $q\le cs$, $N\le e^{cs}$ and the threshold of Lemma~\ref{lem:packing} for $r,c$ is met. All these requirements depend only on $q$.

We prove $\Phi_t\le e^{a_t s}$ by induction along every history. Initially $\Phi_0=N$. Given the bound at time $t<T$, every row has $m_R(t)\le2a_t s\le s$ and $h_t\ge s$. Lemma~\ref{lem:many} gives $q$ candidates, each missing at most $16a_t L_t\le s$ rows of total weight at most $16a_t\Phi_t$. The reserve assignment in Section~\ref{sec:rows} therefore works for all of them.

Complete each candidate with fresh vertices in all unfilled main and reserve parts, the round marker, and its own identifier. It avoids every past winner since its ordinary points and borrowed vertices are live and all other vertices are new. It meets every past loser either through the corresponding row or by repair. Whichever candidate wins, retire its ordinary points and any reserve vertices it borrowed. The other candidates have enough live ordinary points and fresh reserve vertices to start their own rows and supplies.

Finally $\Phi_t\ge L_t\ge s$ implies $q\le a_t\Phi_t$. By~\eqref{eq:potentialstep},
\[
 \Phi_{t+1}
     \le (1+16a_t)\Phi_t+q-1
     \le (1+17a_t)e^{a_t s}
     \le e^{a_{t+1}s},
\]
where the last step uses $s(a_{t+1}-a_t)\ge20a_t$. This proves the induction. There are finitely many histories, so we can fix a common finite set of labels in each part for the entire construction. The private identifiers ensure simplicity. The total number of parts is $N+3s+2=(q+5)s+2$.
\end{proof}

\section{The size of the improvement}\label{sec:open}

The two theorems leave a quantitative question. How quickly does $g(k)=k\rho_k-1$ tend to zero? The proof of Theorem~\ref{thm:gain} loses most of its quantitative strength in the two choices of scale in Section~\ref{sec:scales} and in the treatment of small optima. On the other side, Appendix~\ref{app:rate} reduces the rank of the packing problem from exponential in $q$ to linear in $q$, giving $g(k)=O(\ln\ln k/\ln k)$. A first question is whether $\rho_k\ge 1/k+\Omega(1/k^2)$.

\appendix
\section{Weighted packing in a linear hypergraph}\label{app:packing}

We prove Lemma~\ref{lem:packing}. The goal is to select each edge with probability close to $1/D$ on average with respect to its weight. If we propose an edge with probability $p$ and reject it, we can compensate each remaining neighbour by multiplying its probability by $1/(1-p)$. This preserves the neighbour's marginal in expectation. The issue is that repeated compensation can make a probability too large. We will disable proposals at vertices where too much compensation has accumulated, and bound the weight lost in doing so.

\begin{proof}[Proof of Lemma~\ref{lem:packing}]
Let $E$ be the index set of edges, identifying an index with its edge in set operations. Write $W=\sum_{i\in E}w_i$ and put
\[
            x=\frac{1-3c}{D},\qquad B=\frac{1}{c^rD}.
\]
Assume $D$ is large enough that $B\le1/2$. Process the edges in a fixed order. Let $S$ denote the unprocessed indices. Initially $S=E$, each $j\in S$ has tentative probability $z_j=x$, and each vertex has a multiplier $P_v=1$.

\paragraph{The update.}
For the next edge $i$, set $p=z_i$ if $P_v\ge 2c$ for all $v\in i$, and set $p=0$ otherwise. Accept $i$ with probability $p$ and remove it from $S$ in either case. Multiply $P_v$ by $1-p$ for each $v\in i$. For each remaining $j$ meeting $i$, set $z_j$ to zero on acceptance and to $z_j/(1-p)$ on rejection. All other entries stay unchanged.

The following inequalities hold throughout the process.
\begin{equation}\label{eq:multiplier}
       c\le P_v\le1,\qquad 0\le z_j\prod_{v\in j}P_v\le x
                    \quad(j\in S).
\end{equation}
Indeed they hold initially and imply $z_i\le x/c^r\le B$. Hence each changed multiplier stays at least $c$. By linearity, a remaining neighbour meets $i$ in exactly one vertex, so the increase in $z_j$ on rejection is cancelled by the decrease in exactly one multiplier. This proves~\eqref{eq:multiplier} by induction. All neighbours of an accepted edge have probability zero thereafter, so the accepted edges form a matching.

Conditional on the past, the expected new value of each remaining $z_j$ is its old value. Thus the expected decrease in the accepted weight plus $\sum_{j\in S}w_j z_j$ at this step is precisely $(z_i-p)w_i$. We will show that the sum of these expected losses is at most $cW/D$.

\paragraph{Measuring the loss from disabling an edge.}
For each vertex define
\[
  F_v=\sum_{j\in S:\,v\in j} z_j,\qquad
  Y_v=3c-P_v(1-F_v),\qquad
  W_v(S)=\sum_{j\in S:\,v\in j} w_j .
\]
The factor $P_v$ makes the scaled slack $P_v(1-F_v)$ invariant on rejection of an incident edge with $p=z_i$. Initially $F_v\le1-3c$ and $Y_v\le0$. If $P_v<2c$, then $Y_v\ge c$. Thus the positive part of $Y_v$ detects vertices where an incident proposal may be disabled. Use the potential
\[
                         \Psi=B\sum_v W_v(S)\pos{Y_v}^2 .
\]
First replace $S$ by $S'=S\setminus\{i\}$ in the coefficients $W_v(S)$ alone. This decreases $\Psi$ by at least $c^2(z_i-p)w_i$. Indeed, if $p<z_i$, one vertex of $i$ has $Y_v\ge c$ and $B\ge z_i$.

\paragraph{The cost of updating the slack.}
Primes refer to the state after the update. If $v\in i$, then $F'_v\le(F_v-z_i)/(1-p)$, so $Y'_v\le Y_v+P_v(p-z_i)\le Y_v$. If $v\notin i$, let $n_{iv}$ be the number of original edges through $v$ meeting $i$, and let $t$ be the sum of $z_j$ over such edges still in $S'$. Each vertex of $i$ occurs with $v$ in at most one edge, so $n_{iv}\le r$ and $t\le n_{iv}B$. The change $d=Y'_v-Y_v$ is $-P_vt$ with probability $p$ and $P_vtp/(1-p)$ otherwise. Conditional on the past, its mean is zero and its second moment is at most
\[
                 \frac{p(P_vt)^2}{1-p}
                    \le 2B(n_{iv}B)^2\le 2r B^3 n_{iv}.
\]
Using $\pos{y+d}^2\le\pos{y}^2+2\pos{y}d+d^2$ gives
\[
        \E[\Psi'\mid\text{past}]+c^2(z_i-p)w_i
                 \le \Psi+2rB^4\sum_{v\notin i}W_v(E)n_{iv}.
\]
For fixed $v$ we have $\sum_{i:\,v\notin i}n_{iv}\le rD^2$, by choosing an edge through $v$, a vertex on that edge, and an edge through the chosen vertex. Also $\sum_v W_v(E)\le rW$. Sum the last inequality in expectation over the fixed order. Since $\Psi$ starts at zero and stays nonnegative, the total expected loss is at most
\[
              \frac{2r^3B^4D^2}{c^2}\,W\le\frac{c}{D}\,W
              \quad\text{for }D\ge 2r^3 c^{-(4r+3)} .
\]
The expected accepted weight is at least $xW-cW/D=(1-4c)W/D$, so some matching achieves this bound.
\end{proof}

\section{A quantitative upper bound}\label{app:rate}

We refine the construction of Section~\ref{sec:adversary} to let $q$ grow with $k$. The main obstacle is the rank of the dual hypergraph. In Lemma~\ref{lem:many} we used linearity to discard points lying on too many rows. That argument requires a large cutoff. Instead, we will control how many rows acquire a given point. An edge must meet almost every old row, but only a subset of its points needs to enter the new row if it loses. Choosing this subset carefully keeps the dual rank small enough to use Appendix~\ref{app:packing}.

\begin{theorem}\label{thm:rate}
For simple $k$-partite $k$-uniform inputs and hence also for general inputs of rank at most $k$,
\[
                   k\rho_k\le 1+O\left(\frac{\ln\ln k}{\ln k}\right).
\]
\end{theorem}

\paragraph{From weights to marginals.}
Under the hypotheses of Lemma~\ref{lem:packing}, with $D\ge 2r^3 c^{-(4r+3)}$, there is a distribution on matchings with marginal $(1-4c)/D$ on every edge. To see this, let $K$ be the convex hull of the matching incidence vectors and let $a$ be the vector with these constant coordinates. The set $K$ is downward closed in the nonnegative orthant, by independently thinning the edges of a random matching. If $a\notin K$, its nearest point $b\in K$ has $b\le a$ coordinatewise. Put $w=a-b\ge0$. Minimizing squared distance along every segment from $b$ to $y\in K$ yields
\[
              \ip{w}{y}\le\ip{w}{b}<\ip{w}{a},
\]
contrary to Lemma~\ref{lem:packing} applied to $w$.

\paragraph{Parameters.}
For sufficiently large $k$ put
\[
 q=\left\lfloor10^{-6}\frac{\ln k}{\ln\ln k}\right\rfloor,\qquad
 s=\left\lfloor\frac{k-2}{q+5}\right\rfloor,\qquad
 B=64q,\quad \eta=q^{-40}.
\]
Keep $N=(q+2)s$, $T=qs$ and $h_t=T+s-t$. We use the marginal statement with $r=B$, $c=\eta/4$ and $D\ge s$. Indeed $s=k^{1-o(1)}$ and
\[
 \ln\bigl(2B^3(4/\eta)^{4B+3}\bigr)
           =(10240+o(1))q\ln q < \tfrac12\ln k .
\]
In particular the degree threshold holds. We also have $q\le\eta N$ and $2^B\ln(qN)\le N$ for large $k$, since $2^B=k^{o(1)}$.

\subsection{Two tests for the old rows}\label{sec:two-tests}

At the beginning of round $t+1$ write $M_t=\max_R m_R(t)$, $h=h_t$ and $D=h+M_t$. We will maintain the following condition. In every row at most $\eta N$ points belong to $B$ or more rows. Temporarily exclude these points from the round. Construct its $q$ candidates in succession, also omitting all points used by earlier candidates in the round. The old rows remain fixed, so each dual degree lies between $h-\eta N-q$ and $D$. The surviving dual has rank at most $B$.

Take a random matching with the stated marginals and let $C$ be its ordinary points. As a row is hit at most once, its probability of being missed is at most
\[
      1-\frac{(1-\eta)(h-\eta N-q)}{h+M_t}
                    \le p_t:=\frac{M_t+3\eta N}{h_t}.
\]
Require that $C$ pass the two tests
\begin{equation}\label{eq:tests}
  |D_t(C)|\le8p_t qN,\qquad
  \sum_{R\in D_t(C)}w_R\le8p_t\Phi_t ,
\end{equation}
where $w_R,\Phi_t$ are as in~\eqref{eq:potential}. Since there are at most $qN$ rows, each test fails with probability at most $1/8$ by Markov's inequality.

We check that these tests suffice for the reserve bounds along every history. For any prefix satisfying~\eqref{eq:tests}, iterating~\eqref{eq:potentialstep} gives
\[
 \Phi_t\le \bigl(N+(q-1)t\bigr)\prod_{i<t}(1+8p_i),\qquad
 M_t\le 2\ln(qN)+16\sum_{i<t}p_i .
\]
With $A=2\ln(qN)+3\eta N\le4\eta N$, substitution and induction give
\[
 p_t\le \frac{A}{h_t}\prod_{i<t}(1+16/h_i)
      \le \frac{A}{h_t}(h_0/s)^{16}=O(q^{-23}).
\]
Indeed $A+16\sum_{i<t}p_i$ grows by a factor at most $1+16/h_t$ at the next step, and $\sum_{i<T}1/h_i\le\ln(h_0/s)$. The same estimate holds at $t=T$. Thus $M_t\le s$ and $8p_t qN\le s$ for sufficiently large $k$. In particular any $C$ passing both tests contains at least $N-s=h_0$ points by counting the main rows.

For such a $C$, draw a uniform subset $S\subseteq C$ of size $h_t-1$ to serve as a new row if the candidate loses. Set $S=\varnothing$ when either test fails. For any particular point $x$, before conditioning on the tests,
\begin{equation}\label{eq:subsample}
        \Pp(x\in S)\le \frac{1-\eta}{D}\frac{h_t-1}{h_0}
                      \le \frac{2}{N}.
\end{equation}
The factor $(h_t-1)/h_0$ compensates for the larger matching marginals near the end of the construction.

\subsection{Controlling the number of rows per point}

Let $d(x)$ count the rows containing a live point $x$. Give it weight $u(x)=2^{d(x)}$ and define
\[
                   W_R=\sum_{x\in R}u(x),\qquad U=2^B .
\]
A row contains at most $W_R/U$ points of multiplicity at least $B$. We need this bound separately for each row. During a round we immediately double the weight of every point in the chosen subset $S$ of each candidate, tentatively counting its new row. No point is used twice within the round. When the winner is selected, all its ordinary points disappear, and the other tentative rows become actual rows. The retained point weights are then correct.

Let $j$ count individual candidates already selected across all rounds, and write $P_j=(1+8/N)^j$. We will bound $W_R$ on a scale growing like $P_j$, allowing extra room at the birth of a loser row. Put $z_R=1$ for main rows and $z_R=64$ for loser rows. Define a second potential, summed over the old rows during each round,
\begin{equation}\label{eq:psirow}
              \Psi_j=\sum_R\exp\left(\frac{W_R}{z_R U P_j}\right).
\end{equation}
We claim we can keep $\Psi_j\le L e^{2N/U}$, where $L$ is the current number of rows in the sum. Initially every main row has weight $2h_0\le2N$. Whenever the bound holds, each individual term gives
\begin{equation}\label{eq:smallW}
               W_R\le z_R P_j(2N+U\ln(qN))\le3N z_R P_j .
\end{equation}
At a round boundary $P_j\le e^{8q}$ since $j\le qT\le qN$. Thus the required exclusion condition follows from
\[
                  W_R/U\le 192N e^{8q}2^{-64q}\le\eta N .
\]

\paragraph{Selecting the next candidate.}
Assume the bound on $\Psi_j$ holds. In addition to~\eqref{eq:tests}, impose a third test using the current point weights,
\[
                 \sum_{x\in S}u(x)\le\frac{16}{N}
                                      \sum_{x\ \mathrm{live}}u(x).
\]
It fails with probability at most $1/8$ by~\eqref{eq:subsample}. All three tests therefore pass with probability at least $5/8$. Under this conditional law, $\Pp(x\in S)\le4/N$. For a fixed old row let $Y$ denote the increase in $W_R$ from the tentative doubling. Then $\E Y\le4W_R/N$ and $0\le Y\le U$. The latter follows because $S$ meets $R$ at most once, and any selected point was below the cutoff and has not previously been doubled in the round.

These two estimates explain the normalization in~\eqref{eq:psirow}. For $b=z_R U P_{j+1}$ we have $Y/b\le1$, so $e^x\le1+2x$ on $[0,1]$ gives
\[
        \E e^{(W_R+Y)/b}
          \le e^{W_R/b}\left(1+\frac{8W_R}{Nb}\right)
          \le \exp\left(\frac{W_R}{z_R U P_j}\right).
\]
Summing shows that some passing candidate and proposed row keep the old-row potential from increasing. Fix one such pair deterministically.

\paragraph{Inserting the new rows.}
At the end of a round the deletion of the winner's points can only decrease the old-row terms. For a new loser row, consider the step $j$ just before its candidate was selected. The main rows partition the live points, so~\eqref{eq:smallW} bounds their total weight by $3N^2P_j$. The third test bounds the proposed row's weight before doubling by $48NP_j$. After doubling it is at most $96NP_j$, and later candidates of this round avoid it. Since $96/64<2$ and $P_j$ is nondecreasing, the new term is at most $e^{2N/U}$. This preserves the claimed bound when all new rows are inserted, closing the induction.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:rate}]
The construction and the reserve assignment of Section~\ref{sec:rows} now work for every history. Pad from $(q+5)s+2$ parts to $k$ as before. Lemma~\ref{lem:game} and $k\le(q+6)s$ give $k\rho_k\le 1+7/(q-1)$. Substituting the chosen $q$ proves the theorem.
\end{proof}

\section{Formal verification}\label{app:lean}

The separate formalization uses Lean and mathlib~4.37.0. The original version used~4.19.0. The entry point \texttt{Matching.lean} imports \texttt{UniformGain.lean} and the proof of the upper bound.

\paragraph{Quantifiers.}
The function \texttt{UniformGain.epsilon} takes only $k$ as input. For every integer $k\ge3$, the theorem \texttt{UniformGain.finiteBound} proves $\eps_k>0$ and
\[
 \forall n\in\mathbb N,\quad
 \forall \sigma=(e_1,\ldots,e_n)\text{ of rank at most }k,\quad
 \E[\ALG(\sigma)]\ge \bigl(1/k+\eps_k\bigr)\OPT(\sigma).
\]
Here $\OPT$ is the maximum cardinality of a subset of arrival indices whose edges are pairwise disjoint. Both $k$ and $n$ are unbounded. Vertices have natural-number labels, indices start at zero, and the formal statement also allows empty edges.

\paragraph{The output law.}
An \texttt{Online.Policy} specifies the expectation of every real function of the accepted indices. Lean proves that the expectations of indicators define a probability distribution supported on feasible matchings and that integration against this law recovers every expectation. The joint law on any prefix is independent of the continuation and the horizon. One can therefore implement the policy sequentially by conditioning on past decisions, rejecting on histories of probability zero.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Structural bound with~\eqref{eq:delta} & \texttt{UniformGain.structuralDelta}\\
Exact and sampled gains, \eqref{eq:exactgain} and~\eqref{eq:epsilon} & \texttt{UniformGain.exact}, \texttt{UniformGain.sampled}\\
Formulas~\eqref{eq:delta} and~\eqref{eq:epsilon} & \texttt{UniformGain.equation29}, \texttt{UniformGain.equation32}\\
One function for all inputs & \texttt{UniformGain.oneFunction}\\
Theorem~\ref{thm:gain}, comparison with $\OPT$ & \texttt{UniformGain.finiteBound}\\
Explicit bound on $\rho_k$ & \texttt{UniformGain.boundedRank}\\
Prefix consistency & \texttt{Gain.sampled\_online}, \texttt{UniformGain.consistent}\\
Number of simulated draws & \texttt{Gain.Stream.work\_bound}\\
Integer cutoff and grid sampling & \texttt{Gain.Stream.integer\_step}, \texttt{Gain.uniform\_draw}\\
Weighted packing, Lemma~\ref{lem:packing} & \texttt{Round.packing}\\
Hard distribution, Theorem~\ref{thm:upper} & \texttt{Batch.upper\_bound}\\
Transfer to edge arrivals & \texttt{Online.induced\_legal}, \texttt{Online.fixed\_input}\\
Corollary~\ref{cor:limit}, simple uniform and rank $\le k$ & \texttt{Online.uniform\_rank}, \texttt{Online.bounded\_rank}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Scope.}
Lean verifies the explicit gains and the limit $k\rho_k\to1$ for edge arrivals. The remaining bit-complexity analysis in Section~\ref{sec:sampling}, the sharper rate in Appendix~\ref{app:rate}, and the vertex-arrival reduction in Corollary~\ref{cor:vertex} are outside the formalization.

\paragraph{Reproduction.}
From the project root, run \texttt{lake exe cache get} and \texttt{lake build}. Then run \mbox{\texttt{lake env lean Matching.lean}} to see the statements and their axiom dependencies. The transcript in \texttt{audit.txt} lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} for the audited results.

\phantomsection\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
OpenAI's ChatGPT was used extensively in developing the algorithms and proofs, constructing the Lean formalization, and drafting this manuscript.

\clearpage
\phantomsection
\end{document}